\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finiteness of universally optimal configurations on spheres},
  pdfsubject={Discrete geometry and energy minimization on spheres}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\qedmain}{\renewcommand{\qedsymbol}{$\blacksquare$}}
\title{Finiteness of universally optimal configurations on spheres}
\author{Bo Ning\\[3pt]
{\small College of Computer Science, Nankai University}\\
{\small Tianjin 300350, P.R. China}\\
{\small \href{mailto:bo.ning@nankai.edu.cn}{bo.ning@nankai.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that for every fixed $d\ge3$ there are only finitely many
universally optimal finite subsets of $S^{d-1}$ up to orthogonal
transformations, as conjectured by Cohn and Kumar. More generally,
the same conclusion holds for balanced configurations with bounded
ratio of covering radius to minimum distance.
\end{abstract}

\section{Introduction}

How should one place $N$ points on a sphere to minimize their
mutual potential energy? Already for five points on $S^2$, the
answer depends on the potential. Schwartz~\cite[Theorem~1.1]{Schwartz} proved
that the triangular bipyramid is the unique minimizer of the
Coulomb energy up to congruence. For the Riesz potential
$\norm{x-y}^{-s}$, he subsequently showed that, among positive
exponents, the triangular bipyramid is the unique minimizer
precisely for $0<s<s_*$, where
$s_*=15.048077\ldots$~\cite[Theorem~1.2.3]{Phase}.
When does a single configuration minimize all the energies in a
given class?

For a finite set $X\subset S^{d-1}\subset\R^d$ and a function
$f\colon(0,4]\to\R$, write
\[
 E_f(X)=\sum_{\{x,y\}\subset X} f(\norm{x-y}^2),
\]
where the sum is over unordered pairs of distinct points. All
distances are chordal. A function $f$ is \emph{completely monotonic}
if $(-1)^j f^{(j)}(r)\ge0$ for all $j\ge0$ and $0<r\le4$.
Following Cohn and Kumar~\cite{CK}, we call $X$ \emph{universally
optimal} if it minimizes $E_f$ among the $|X|$-point subsets of
$S^{d-1}$ for every completely monotonic $f$. In particular, $X$
must minimize the Riesz energies $f(r)=r^{-s/2}$ and the Gaussian
energies $f(r)=e^{-ar}$ for every $s,a>0$.

On the circle, a regular $N$-gon is universally optimal for every
$N\ge3$. On $S^2$, the complete list for $N\ge2$ consists of an
antipodal pair, an equilateral triangle on a great circle and the
vertex sets of the regular tetrahedron, octahedron and icosahedron.
As Cohn and Kumar~\cite[p.~106]{CK} observed, this follows from
Leech's classification of equilibria~\cite{Leech} together with
their analysis of five points. They conjectured that the list
remains finite in every fixed higher dimension. The conjecture
was also recorded by Bannai and Bannai~\cite[p.~1413]{BB}.
Our first result proves it.

\begin{theorem}\label{t:ck}
For every fixed $d\ge3$, there are only finitely many universally
optimal finite subsets of $S^{d-1}$ up to orthogonal transformations.
\end{theorem}

For the harmonic potential $\norm{x-y}^{2-d}$ on $S^{d-1}$, $d\ge3$,
Yudin~\cite[Theorems~2 and~3]{Yudin} used spherical harmonics to obtain sharp energy
bounds for $d+1$ and $2d$ points. The regular simplex and the
cross polytope attain these bounds, respectively.

Cohn and Kumar~\cite[Theorem~1.2]{CK} used linear programming
to prove that every \emph{sharp} configuration is universally
optimal. A finite set $X$ with $\ell$ distinct distances is sharp
if it is a spherical $(2\ell-1)$-design, that is, if every polynomial
of degree at most $2\ell-1$ has the same average over $X$ as over
the sphere. Examples include the normalized minimal vectors of
the $E_8$ and Leech lattices, giving $240$ points on $S^7$ and
$196\,560$ points on $S^{23}$, respectively~\cite[Table~1]{CK}.
Cohn, Kumar, Miller, Radchenko and Viazovska~\cite[Theorem~1.4]{CKMRV}
proved that these lattices minimize the lower energy per particle
at fixed density for every completely monotonic function of
squared distance on $(0,\infty)$.

For fixed $d\ge3$, Boyvalenkov, Dragnev, Hardin, Saff and
Stoyanova~\cite[Corollary~4.7]{BDHSS} showed that sharp configurations
have only finitely many possible sizes. If $X$ is an $\ell$-distance
spherical $(2\ell-2)$-design, $\ell\ge2$, its distance relations form
a $Q$-polynomial association scheme~\cite[Theorem~2.4]{BB}.
By Delsarte, Goethals and Seidel~\cite[Theorem~7.4 and Remark~7.6]{DGS},
its first nontrivial idempotent is $d/|X|$ times the Gram matrix
and has rank $d$. Martin and Williford~\cite[Corollary~4.2]{MW}
proved finiteness for fixed first multiplicity $d\ge3$. Each scheme
has finitely many primitive idempotents, giving only finitely many
Gram matrices up to relabeling.

The regular $600$-cell on $S^3$ lies outside this argument.
Its $120$ vertices determine eight distances and have design
strength $11$, whereas $2\ell-2=14$. Cohn and
Kumar~\cite[Theorem~1.2]{CK} proved its universal optimality.
Boyvalenkov et al.~\cite[Theorem~5.2]{Lift} later gave another
proof using the Levenshtein bounds. Cohn, de Laat and
Leijenhorst~\cite[Theorem~4.1]{CLL} used semidefinite programming
to prove the universal optimality of the $288$-point
Nordstrom--Robinson spherical code on $S^{15}$.

For ten points on $S^3$, Cohn and Woo~\cite[Conjecture~13]{CW}
conjectured that the Petersen code or the orthogonal pentagon code
minimizes the energy for every completely monotonic potential.
Cohn, G\'omez-Serrano, Kryvonos, Liehr and
Taylor~\cite[Theorems~1.2(ii) and~1.3]{CGKLT} proved this
minimization statement for Riesz energies with $s>0$. Up to
congruence the pentagon code alone minimizes for $0<s<2$, the
Petersen code alone for $s>2$, and precisely these two codes
minimize for $s=2$. Thus no ten-point set on $S^3$ is universally optimal.

For general potentials Cohn found a counterexample, recorded by
Kryvonos, Liehr and Taylor~\cite[Theorem~1.4 and Proposition~7.6]{KLT}.
Let $A$ consist of the vertices of a regular $4$-simplex and
their antipodes. For $f(r)=(2-r/2)^3+\lambda(2-r/2)^k$
with $k=14$ and $\lambda=1/300$, $A$ has lower energy than
either code. Zhong, Kashima, Li and Mao~\cite[Theorems~1--3]{ZKLM}
proved that for each integer $k\ge14$ and all sufficiently small
$\lambda>0$, $A$ is the unique global minimizer up to congruence.
They also proved that $A$ and the orthogonal pentagon code are
the only ten-point spherical $3$-designs on $S^3$ up to congruence.

We use two necessary conditions for universal optimality. Put
$m=d-1$. A finite set $X\subset S^m$ is \emph{balanced} if
\begin{equation}\label{eq:bal}
 \sum_{y\in X:\,\ip{x}{y}=t}(y-tx)=0
 \qquad (x\in X,\ -1<t<1).
\end{equation}
Thus every nonempty shell about $x$ has centroid on $\R x$.
Cohn and Woo~\cite[Theorems~1 and~2, Appendix~B]{CW} used balance
of antipodal lifts, Leech's theorem and three-point bounds to
classify the universal optima in the real projective plane.

Ballinger et al.~\cite[Section~1.1 and Table~2]{Ball} used balance
to identify candidate universal optima of $40$ points on $S^9$
and $64$ on $S^{13}$.
Cohn, Elkies, Kumar and Sch\"urmann~\cite[Section~3]{CEKS}
constructed a balanced set of $25$ points on $S^{11}$ with
trivial symmetry group.

\newpage
The second condition concerns covering. For $|X|\ge2$, let
\[
 \delta(X)=\min_{x,y\in X,\ x\ne y}\norm{x-y},\qquad
 \rho(X)=\max_{z\in S^m}\min_{x\in X}\norm{z-x}
\]
denote the minimum distance and the covering radius, respectively.
Their ratio $\rho(X)/\delta(X)$ is the \emph{mesh ratio}.
By Bondarenko, Hardin and Saff~\cite[Theorem~3]{BHS},
for fixed $N$ every limit of $N$-point Riesz $s$-energy minimizers
as $s\to\infty$ has mesh ratio at most one. This applies to every
universal optimum.

Our main result requires only balance and a uniform bound on the mesh ratio.

\begin{theorem}\label{t:main}
For each $m\ge2$ and each $C>0$, there are only finitely many
balanced sets $X\subset S^m$ with $|X|\ge2$ and $\rho(X)\le C \delta(X)$,
up to orthogonal transformations.
\end{theorem}

For $m=2$, Leech's classification~\cite{Leech} (see also~\cite[Theorem~1.1]{PW})
shows that every sufficiently large balanced set is a regular
$N$-gon on a great circle, possibly with both poles added. A point
at latitude $\pi/4$ gives $\rho(X)\ge2\sin(\pi/8)$, while
$\delta(X)\le2\sin(\pi/N)$. A bound on the mesh ratio thus bounds
$N$. Regular polygons show why the covering hypothesis is needed for $m\ge2$.

For fixed $s>m$, Hardin, Saff and Whitehouse~\cite[Theorem~5]{HSW}
bounded the mesh ratio of Riesz $s$-energy minimizers on $S^m$
in terms of $m$ and $s$. By Theorem~\ref{t:main}, only finitely
many \emph{balanced} minimizers occur up to congruence for $m\ge2$
as the cardinality varies.

Sloan and Womersley's criterion~\cite[Theorem~5]{SW}
implies that a balanced $X$ is a spherical $L$-design whenever
$L\ge1$ and $2\arcsin(\rho(X)/2)<1/(L+1)$. Indeed, the left
side is the geodesic covering radius, and~\eqref{eq:bal} gives
stationarity of their polynomial energy by grouping its gradient
by distance. This controls the design strength without bounding $|X|$.

To prove Theorem~\ref{t:main} we must rule out arbitrarily large
balanced sets of bounded mesh ratio. Rescaling by the minimum
distance gives a Euclidean limit. Its shells have their centers
as centroids, the Euclidean balance condition of Cohn, Elkies,
Kumar and Sch\"urmann~\cite[Section~5]{CEKS}. Pierson and
Wellman~\cite[Theorem~1.2]{PW} classified noncollinear balanced
sets in the plane with an attained positive minimum distance.
Our proof requires no classification of the limit set.

Every Euclidean lattice is balanced. To obtain more information
we distinguish distances that coincide only in the limit.
Cohn and Kumar~\cite[Section~6.3]{CKLeech} used approximate inner
products of normalized nearly minimal vectors to recover the
association scheme of the minimal vectors of the Leech lattice.
Here we partition each limiting shell by \emph{exact} distance
equalities on the sphere and prove that each part has the same
centroid as the whole shell.

Lemmas~\ref{l:inner} and~\ref{l:def} compare distant points with
nearer ones to obtain a deformation of polynomial growth.
Averaging extends it to a polynomial on $\R^m$. On each fixed ball
the oscillation of a discrete second moment tends to zero. By
equivalence of norms on a polynomial space, the limiting change
in squared distance depends only on the displacement. Euler's
identity then yields a contradiction for $m\ge2$.

The obstruction is local. If $h=\delta(X)$ is sufficiently small
and $\rho(X)\le Ch$, Corollary~\ref{c:local} gives, within $Kh$ of
each point of $X$, a center $x\in X$ with a shell of radius at most
$Kh$ whose centroid lies at least $ch^3$ from $\R x$. Here $K,c>0$
depend only on $m$ and $C$.

We use the following notation. Vectors are columns, with inner
product $\ip{x}{y}=x^\top y$ and Euclidean norm $\norm{x}$.
We write $B_R(x)$ for the closed ball of radius $R$ about $x$
and $B_R=B_R(0)$. For $x\in X\subset S^m$, let
$X_r(x)=\{y\in X:\norm{y-x}=r\}$ denote the shell of radius $r$
about $x$ and let $\pi_x(y)=y-\ip{x}{y}x$ denote the orthogonal
projection of $y$ onto $T_xS^m=x^\perp$.

Section~\ref{sec:sketch} derives Theorem~\ref{t:ck} from Theorem~\ref{t:main}
and outlines the proof. Sections~\ref{ss:limit}--\ref{ss:normal} construct the
limit and its deformation. Sections~\ref{ss:average}--\ref{ss:moments}
complete the proof by polynomial extension and a discrete second
moment estimate. Section~\ref{ss:local} proves Corollary~\ref{c:local}.

\clearpage
\setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\section{Proof sketch}\label{sec:sketch}

\begin{proof}[Proof of Theorem~\ref{t:ck} assuming Theorem~\ref{t:main}]
\qedmain
The cases $|X|\le1$ are immediate. Let $X\subset S^m$ be
universally optimal with $m=d-1$ and $N=|X|\ge2$. We recall
the argument of Cohn, Elkies, Kumar and
Sch\"urmann~\cite[Section~1]{CEKS} that $X$ is balanced.
Fix $x\in X$, list the distinct positive distances from $x$ as
$r_1<\cdots<r_\ell$, and put
\[
 V_j=\sum_{y\in X_{r_j}(x)}\pi_x(y)\qquad(1\le j\le\ell).
\]
For $\xi\perp x$ move $x$ along
$x(t)=(x+t\xi)/\norm{x+t\xi}$, leaving all other points fixed.
For small $|t|$ the points remain distinct, and $x'(0)=\xi$.
Since $X$ minimizes the Riesz $s$-energy
for every $s>0$, differentiation at $t=0$ gives
\begin{align*}
 0&=\left.\frac{d}{dt}\sum_{y\in X\setminus\{x\}}
                  \norm{x(t)-y}^{-s}\right|_{t=0}\\
   &=-s\sum_{y\in X\setminus\{x\}}\norm{x-y}^{-s-2}\ip{x-y}{\xi}
     =s\left\langle\sum_{j=1}^{\ell} r_j^{-s-2}V_j,\xi\right\rangle .
\end{align*}
Here $\ip{x-y}{\xi}=-\ip{\pi_x(y)}{\xi}$. The vector in the
last inner product belongs to $x^\perp$. As $\xi$ is arbitrary
in $x^\perp$, we have $\sum_j r_j^{-s-2}V_j=0$.
Multiplying by $r_1^{s+2}$ and letting $s\to\infty$ gives
$V_1=0$, since $r_1/r_j<1$ for $j>1$. Removing the first
term and repeating the argument in order of increasing radius
gives $V_j=0$ for every $j$. Since $\ip{x}{y}=1-r_j^2/2$
on $X_{r_j}(x)$, this proves~\eqref{eq:bal}.

The bound $\rho(X)\le\delta(X)$ follows from
Bondarenko, Hardin and Saff~\cite[Theorem~3]{BHS} by taking
the constant family of minimizers $X_s=X$. In this case we
can also see the bound directly. Let $x$ be an endpoint of a
closest pair and choose $z\in S^m$ with $\dist(z,X)=\rho(X)$.
Since $X$ is finite, $\rho(X)>0$ and $z\notin X$. Replacing
$x$ by $z$ and cancelling the energies of all unchanged pairs
gives, for every $s>0$,
\[
 \delta(X)^{-s}\le
 \sum_{y\in X\setminus\{x\}}\norm{x-y}^{-s}
 \le \sum_{y\in X\setminus\{x\}}\norm{z-y}^{-s}
 \le (N-1)\rho(X)^{-s}.
\]
It follows that $\rho(X)/\delta(X)\le (N-1)^{1/s}$.
Letting $s\to\infty$ and applying Theorem~\ref{t:main} with
$C=1$ completes the proof.
\end{proof}

To prove Theorem~\ref{t:main}, it suffices to bound $|X|$ in
terms of $m$ and $C$. Indeed, for fixed $m$ and $N$ there are
only finitely many balanced $N$-point subsets of $S^m$ up to
orthogonal transformations. To see this, let
$X=\{x_1,\ldots,x_N\}$ be such a set. For each value $t$ of
$\ip{x_i}{x_j}$ with $i\ne j$, join $i$ and $j$ when
$\ip{x_i}{x_j}=t$ and delete all isolated vertices. The resulting
graph has an edge. Let $A$ be its adjacency matrix, $D$ its
diagonal degree matrix and $M$ the matrix with rows $x_i^\top$
indexed by the remaining vertices. Balance gives
\[
 \sum_{j:\,\ip{x_i}{x_j}=t}x_j=t\,\deg(i)x_i.
\]
For $t=-1$ this identity also holds, since the sole neighbor of
$x_i$ is then $-x_i$. Hence $AM=tDM$. The diagonal entries of
$D$ are positive and some column of $M$ is nonzero, so $t$ is
an eigenvalue of $D^{-1}A$.

There are finitely many graphs on at most $N$ vertices, and each
of the resulting matrices has finitely many eigenvalues. Thus the
entries of the Gram matrix $G=(\ip{x_i}{x_j})_{i,j=1}^N$ belong
to a fixed finite set. If $(y_i)_{i=1}^N$ has the same Gram
matrix, then for each $a\in\R^N$,
\[
 \left\|\sum_i a_i x_i\right\|^2=a^\top G a
 =\left\|\sum_i a_i y_i\right\|^2.
\]
Thus $\sum_i a_i x_i\mapsto\sum_i a_i y_i$ is well defined and
isometric on the span of the $x_i$. Extending orthonormal bases
of the two spans gives an orthogonal transformation of $\R^{m+1}$
taking $x_i$ to $y_i$ for every $i$. Hence each possible Gram
matrix determines the configuration up to an orthogonal transformation.

Suppose that $X_n$ satisfies the hypotheses of Theorem~\ref{t:main}
and $|X_n|\to\infty$. By compactness, $h_n=\delta(X_n)\to0$.
Rescaling about a point of $X_n$ by $1/h_n$ and passing to a
subsequence gives a separated, relatively dense set $P\subset\R^m$.
Each shell about $p\in P$ has centroid $p$. Every lattice has this
property, so we need a further consequence of balance on the sphere.

Distinct distances may coincide in the limit. We pass to a further
subsequence and partition each limiting shell according to which
distances from its center agree for all sufficiently large $n$.
Each class still has its centroid at the shell center. In rescaled
squared distances the vertical coordinate contributes a curvature
term of size $O(h_n^2)$ for each fixed pair. The rescaled horizontal
coordinates $z_n(p)$ need not approach $p$ at that rate.

Let $A_n$ be the linear map agreeing with $z_n$ on a fixed basis
in $P$. We estimate the residual $w_n(p)=z_n(p)-A_np$.
In the quadratic form $v\mapsto\norm{A_nv}^2$ we separate off
the part that is constant on each class, since it cancels when we
compare squared lengths within a class. Write $v^\top J_nv$ for
the remaining part. The Frobenius norm of $J_n$, the residuals on
a fixed ball and $h_n^2$ together determine the normalization.

To bound $w_n(y)$ at a distant point $y$, choose $m+1$ affinely
independent centers $p_i$ near $y/2$. The vectors in the class
$B_i$ of $y-p_i$ have length $\norm{y-p_i}$ and mean zero.
Consequently
\[
 \frac1{|B_i|}\sum_{v\in B_i}\norm{p_i+v}^2
 =\norm{p_i}^2+\norm{y-p_i}^2
 =\tfrac12\norm{y}^2+2\norm{p_i-y/2}^2.
\]
Choosing the $p_i$ close enough to $y/2$ gives a point
$q_i\in p_i+B_i$ with $\norm{q_i}\le4\norm{y}/5$ for each $i$.
The spherical points corresponding to $y$
and $q_i$ are equidistant from the one corresponding to $p_i$ for
all large $n$. Subtracting the first squared-distance identity from
each of the others cancels $\norm{w_n(y)}^2$. For fixed $y$ the
vertical terms are $O_y(h_n^2)$ by convergence of the coordinates.
By affine independence, the resulting $m$ linear estimates bound
$\norm{w_n(y)}$ in terms of the residuals at the nearer points
$p_i,q_i$, the Frobenius norm of $J_n$ and $h_n^2$.

The normalization gives a map $u$ of polynomial growth on $P$.
Radial averages interpolate $u$ and yield a polynomial extension
to $\R^m$. Let $F_T(x,z)$ be the rescaled change in squared
distance in~\eqref{eq:scale}, where $x$ is the center and $z$
is the displacement. As $T\to\infty$, $F_T$ converges on compact
sets to the homogeneous polynomial $F_0(x,z)$ in~\eqref{eq:leading}.
We form a discrete second moment $M_T(x)$ by summing the squares
of $F_T(x,y/T-x)$ over $y\in P$ with a nonnegative radial weight
equal to one on $B_1$ and dividing by $T^m$. The class identities
give $\nabla M_T=0$ on $T^{-1}P$.
Every point is within $C/T$ of this set. A Hessian bound on fixed
balls gives $M_T(x)=M_T(0)+O_R(T^{-1})$ on $B_R$, and $M_T(0)$
is bounded independently of $T$.

The polynomials $F_T(x,\cdot)$ have bounded degree. Equivalence of
norms gives a ball in $B_1$ on which $|F_T(x,\cdot)|$ is at least
half its maximum on $B_1$. Its radius is independent of $x$ and
$T$. For large $T$, relative density supplies at least
a fixed positive multiple of $T^m$ displacements $y/T-x$ in that
ball. Thus $M_T(x)$ bounds the square of the maximum up to a constant
factor. Passing to the limit for each fixed $x$ gives a bound on
$|F_0(x,z)|$ independent of $x$ for $z\in B_1$.

A bounded polynomial in $x$ is constant. Hence $F_0(x,z)=F_0(0,z)$,
first on $B_1$ in the variable $z$ and then everywhere by polynomiality.
Homogeneity gives $F_0(0,tz)=t^{k+1}F_0(0,z)$ with $k\ge2$.
Thus the quadratic part of $F_0(x,z)$ in $z$ vanishes. This gives
$DU(x)+DU(x)^\top=-\alpha xx^\top$, where $U$ is the homogeneous
component of $u$ of degree $k$ and $\alpha$ is the corresponding
curvature coefficient. By~\eqref{eq:degree}, $(U,\alpha)\ne(0,0)$.
Euler's identity determines $U$ in terms of $\alpha$. Testing the
matrix identity in a direction perpendicular to a nonzero $x$ then
forces $\alpha=0$ and $U=0$, a contradiction.

\section{Proof of Theorem~\ref{t:main}}\label{sec:proof}

Fix $m\ge2$ and $C>0$. By Section~\ref{sec:sketch} it suffices to
bound the cardinality. Otherwise, there are balanced configurations
$X_n\subset S^m$ with $\rho(X_n)\le C\delta(X_n)$ and
$|X_n|\to\infty$. Then $h_n=\delta(X_n)\to0$. Indeed, for every
$\varepsilon>0$ the compact sphere is covered by finitely many
balls of radius $\varepsilon/3$. Each ball contains at most one
point of an $\varepsilon$-separated set.

We record how much of the balance hypothesis is used. For a
nonempty shell of radius $r>0$ centered at $x\in X$, write
\[
 \tau_X(x,r)=\frac1{|X_r(x)|}\sum_{y\in X_r(x)}\pi_x(y)
 =\frac1{|X_r(x)|}\sum_{y\in X_r(x)}\big(y-\ip{x}{y}x\big).
\]
The norm of $\tau_X(x,r)$ is the distance from the centroid of
the shell to the line $\R x$. For a balanced set every such vector
is zero, including the case $r=2$, when the shell consists of $-x$.

We prove a slightly stronger assertion. Let $X_n\subset S^m$ now
be arbitrary finite sets with $|X_n|\ge2$, without assuming balance.
Choose $a_n\in X_n$ and let $h_n>0$ tend to zero. Suppose that
\begin{equation}\label{eq:packcover}
 \delta(X_n)\ge h_n,\qquad \rho(X_n)\le Ch_n.
\end{equation}
We shall use only the following local condition in place of exact
balance. For every fixed $R>0$ we assume
\begin{equation}\label{eq:local}
 \lim_{n\to\infty}
 \max_{\substack{x\in X_n,\ \norm{x-a_n}\le Rh_n\\
                  0<r\le Rh_n,\ (X_n)_r(x)\ne\varnothing}}
 \frac{\norm{\tau_{X_n}(x,r)}}{h_n^3}=0,
\end{equation}
where an empty maximum is zero. We will show that no sequence
with $h_n\to0$ satisfies both~\eqref{eq:packcover} and~\eqref{eq:local}.
This will exclude the balanced sequence above and will also
imply Corollary~\ref{c:local}.

\subsection{The limiting distance classes}\label{ss:limit}

For each $n$, apply an orthogonal transformation taking $a_n$
to the north pole $e_{m+1}$. This preserves distances and the
norms of the mean tangential projections in~\eqref{eq:local}.
Parametrize the open upper hemisphere by
\[
 \Phi_n(z)=\big(h_nz,\sqrt{1-h_n^2\norm{z}^2}\big),\qquad
 z\in\R^m,\quad \norm{z}<h_n^{-1}.
\]
Let $P_n$ consist of all $z$ in this domain with $\Phi_n(z)\in X_n$.
In particular, $0\in P_n$.

We first compare distances in $P_n$ with the corresponding
rescaled distances on the sphere. Fix $R>0$. When $h_nR\le1/2$, the gradient of the last coordinate
of $\Phi_n$ has norm
$h_n^2\norm{z}/\sqrt{1-h_n^2\norm{z}^2}\le 2Rh_n^2$ on $B_R$.
The mean value theorem, applied to the segment joining $z,w\in B_R$,
therefore gives
\begin{equation}\label{eq:chart}
 \norm{z-w}^2
 \le \frac{\norm{\Phi_n(z)-\Phi_n(w)}^2}{h_n^2}
 \le (1+4R^2h_n^2)\norm{z-w}^2 .
\end{equation}
In particular, distinct points of $P_n\cap B_R$ are at distance
at least $(1+4R^2h_n^2)^{-1/2}$ by~\eqref{eq:packcover}.

For $z\in\R^m$ put $f_n(z)=\dist(z,P_n)$. These functions are
$1$-Lipschitz by the triangle inequality, and
$0\le f_n(z)\le\norm{z}$ since $0\in P_n$. By the
Arzel\`a--Ascoli theorem on $B_1,B_2,\ldots$ and a diagonal
subsequence, $f_n$ converges uniformly on each bounded ball to
a continuous function $f$. Set $P=\{z:f(z)=0\}$. We continue
to use $n$ for subsequence indices.

For each $p\in P$, a nearest point of $P_n$ to $p$ tends to $p$,
as $f_n(p)\to0$. Conversely, if $z_j\in P_{n_j}$ and $z_j\to z$,
then $0\le f_{n_j}(z)\le\norm{z-z_j}\to0$, so $z\in P$.
In particular $0\in P$. For distinct $p,q\in P$, fix
$R>\max\{\norm{p},\norm{q}\}+1$. Their nearest points in $P_n$
are eventually distinct and belong to $B_R$. Letting $n\to\infty$
in the separation bound following~\eqref{eq:chart} gives the
first of the two assertions
\begin{equation}\label{eq:Delone}
 \norm{p-q}\ge1\quad(p,q\in P,\ p\ne q),\qquad
 \dist(z,P)\le C\quad(z\in\R^m).
\end{equation}
To verify the second assertion, fix $z$. For large $n$, the point
$\Phi_n(z)$ exists and tends to the pole. A point of $X_n$ within
$Ch_n$ of $\Phi_n(z)$ exists by~\eqref{eq:packcover} and is then
in the upper hemisphere. Write it as $\Phi_n(w_n)$. Comparing the
first $m$ coordinates gives $\norm{w_n-z}\le C$. A convergent
subsequence of the $w_n$ has limit in $P\cap B_C(z)$. A set
satisfying separation and relative density as in~\eqref{eq:Delone}
is called a Delone set.

For each fixed $p\in P$, there is eventually exactly one point of
$P_n$ within $1/3$ of $p$. Existence follows from $f_n(p)\to0$,
and uniqueness from the separation bound on a fixed ball about
the origin containing $B_{1/3}(p)$. Denote this point by $z_n(p)$
and put $x_n(p)=\Phi_n(z_n(p))$. Then
\[
 z_n(p)\to p,\qquad z_n(0)=0,\qquad x_n(0)=a_n .
\]
Distinct $p,q\in P$ have disjoint $1/3$-balls, so $z_n(p)$ and
$z_n(q)$ are distinct whenever defined. Separation also implies
that $P$ is locally finite and hence countable. If
$\partial B_R\cap P=\varnothing$, then for all large $n$,
\begin{equation}\label{eq:window}
 P_n\cap B_R=\{z_n(p):p\in P\cap B_R\}.
\end{equation}
Indeed, the right side is eventually contained in the left since
the finitely many limit points lie in the interior. If extra
points occurred infinitely often, a subsequence of them would
converge in $B_R$ to a point $p\in P\cap B_R$. Eventually they
would be within $1/3$ of $p$, contradicting uniqueness.

To distinguish distances that become equal only in the limit,
we retain the exact distance equalities in $X_n$. For fixed
$p,q\in P$ define the rescaled distance
\[
 d_n(p,q)=\frac{\norm{x_n(p)-x_n(q)}}{h_n}.
\]
By~\eqref{eq:chart}, $d_n(p,q)\to\norm{p-q}$. Throughout, a
statement about finitely many fixed points of $P$ is understood
for $n$ large enough that all corresponding points are defined.
This threshold may depend on the points.

Enumerate the triples $p,q,q'\in P$. For the first triple
retain an infinite subsequence on which the equality
$d_n(p,q)=d_n(p,q')$ has a fixed truth value. At each subsequent
step do the same for the next triple, retaining an infinite
subsequence of the current one. This is possible because at
least one of the two truth values occurs infinitely often.
Taking the $j$th index in the $j$th subsequence gives a diagonal
subsequence on which each comparison is eventually constant.

For $p\in P$ let $V_p=(P-p)\setminus\{0\}$. On $V_p$ define
\[
 v\sim_p w
 \quad\Longleftrightarrow\quad
 d_n(p,p+v)=d_n(p,p+w)\quad\text{for all sufficiently large }n.
\]
This is an equivalence relation, since the finitely many comparisons
involved in transitivity hold simultaneously for large $n$.
Denote its classes by $\mathcal C(p)$. If $B\in\mathcal C(p)$,
all $v\in B$ have a common norm $r>0$ by passage to the limit.
Thus $B$ is finite. Different classes at $p$ can have the same
norm. We shall use both the individual classes and their unions
at a fixed norm.

Fix $B\in\mathcal C(p)$, take $w\in B$ and set
$r_n=h_nd_n(p,p+w)$. We claim that for all sufficiently large $n$,
\begin{equation}\label{eq:whole}
 (X_n)_{r_n}(x_n(p))=\{x_n(p+v):v\in B\}.
\end{equation}
The inclusion from right to left follows from finiteness of $B$.
For the reverse inclusion, each point $x$ of the shell satisfies
\[
 \frac{\norm{x-a_n}}{h_n}\le d_n(p,0)+d_n(p,p+w)
 =\norm{p}+r+o(1).
\]
The upper bound is uniform in $x$ on the shell. Choose
$R>\norm{p}+r+1$ with $\partial B_R\cap P=\varnothing$.
Every such $x$ is then in the upper hemisphere and its coordinate
in $P_n$ has norm at most $R$, by projection onto the first $m$
coordinates. By~\eqref{eq:window} it equals $z_n(q)$ for some
$q\in P\cap B_R$. Although $q$ may depend on $n$, the set
$P\cap B_R$ is fixed and finite. Thus there is a single index
beyond which all comparisons of $d_n(p,q)$ with $d_n(p,p+w)$
on this list have stabilized. Beyond this index, equality
implies $q-p\in B$. This proves~\eqref{eq:whole}.

By~\eqref{eq:whole}, the local balance condition~\eqref{eq:local}
applies to each class separately. For a map $g$ on $P$ write $\Delta_v g(p)=g(p+v)-g(p)$.
Let $\Pi:\R^{m+1}\to\R^m$ denote projection onto the first $m$
coordinates. On the shell in~\eqref{eq:whole} the inner product
with its center is
\[
 t_n=1-\tfrac12 r_n^2
     =1-\tfrac12 h_n^2 d_n(p,p+w)^2 .
\]
Applying $\Pi$ to the definition of $\tau_{X_n}$ and using
$\Pi x_n(q)=h_n z_n(q)$ gives
\[
 \frac{1}{h_n}\Pi\tau_{X_n}(x_n(p),r_n)
 =\frac1{|B|}\sum_{v\in B}z_n(p+v)-t_n z_n(p).
\]
Subtracting $(1-t_n)z_n(p)$ from both sides yields
\begin{equation}\label{eq:raw}
 \frac1{|B|}\sum_{v\in B}\Delta_v z_n(p)
 =-\frac{h_n^2}2\,d_n(p,p+w)^2 z_n(p)+e_n(p,B),
\end{equation}
where $e_n(p,B)=h_n^{-1}\Pi\tau_{X_n}(x_n(p),r_n)$.
Here $\norm{x_n(p)-a_n}/h_n\to\norm{p}$ and $r_n/h_n\to r$.
Choosing one fixed $R$ larger than both limits in~\eqref{eq:local}
and using $\norm{\Pi}_{\mathrm{op}}=1$ gives
\[
 \frac{\norm{e_n(p,B)}}{h_n^2}
 \le \frac{\norm{\tau_{X_n}(x_n(p),r_n)}}{h_n^3}
 \longrightarrow0 .
\]
This accounts for the third power of $h_n$ in~\eqref{eq:local}.
For exact balance $e_n(p,B)=0$. As
$\Delta_v z_n(p)\to (p+v)-p=v$, letting $n\to\infty$
in~\eqref{eq:raw} gives
\begin{equation}\label{eq:mean}
 \sum_{v\in B}v=0
 \qquad(p\in P,\ B\in\mathcal C(p)).
\end{equation}
Summing~\eqref{eq:mean} over all classes of a fixed length gives
Euclidean balance in the sense of~\cite[Section~5]{CEKS}. The
identity for a single class is stronger. Even when $B$ is only
part of a limiting shell, the centroid of $p+B$ is $p$, and
the corresponding spherical distances in~\eqref{eq:whole} are
exactly equal. We need both facts below.

The next lemma uses only the relative density in~\eqref{eq:Delone}
and the partition into classes of equal-length vectors satisfying
\eqref{eq:mean}. We choose several centers from which a distant point has
the same distance as a point closer to the origin. The choice
of centers will control the inverse of a linear system.

\begin{lemma}\label{l:inner}
Let $\theta=4/5$ and $K=32\sqrt m$. There is $R_0\ge1$ such that
for every $y\in P$ with $R=\norm{y}>R_0$ there exist
$p_i,q_i\in P\cap B_{\theta R}$ for $0\le i\le m$ satisfying
\[
 y-p_i\sim_{p_i}q_i-p_i .
\]
The points $p_0,\ldots,p_m$ are affinely independent, and
\begin{equation}\label{eq:frame}
 \norm{a}\le \frac K R\max_{0\le i\le m}|\ip{y-p_i}{a}|
 \qquad(a\in\R^m).
\end{equation}
\end{lemma}

\begin{proof}
Take $R_0=\max\{1,32\sqrt m\,C\}$. With $e_1,\ldots,e_m$
the standard basis of $\R^m$, choose points of $P$ by
\eqref{eq:Delone} so that
\[
 \norm{p_0-y/2}\le C,\qquad
 \norm{p_i-y/2-(R/8)e_i}\le C\quad(1\le i\le m).
\]
Since $C\le R/32$, all these points satisfy
$\norm{p_i-y/2}\le R/8+C\le R/6$, and hence
$\norm{p_i}\le 2R/3<R$. In particular $y\ne p_i$.

Let $H$ be the $m\times m$ matrix whose $i$th row is
$(p_i-p_0)^\top/R$, $1\le i\le m$. Each row of $H-I/8$ has
norm at most $2C/R$. The operator norm is at most the Frobenius
norm, so
\[
 \norm{H-I/8}_{\mathrm{op}}
 \le 2\sqrt m\,C/R\le 1/16.
\]
Thus $\norm{Ha}\ge\norm{a}/16$ for all $a$, which proves affine
independence. Moreover,
\[
 \frac{R}{16}\norm{a}
 \le\left(\sum_{i=1}^m |\ip{p_i-p_0}{a}|^2\right)^{1/2}
 \le 2\sqrt m\max_{0\le i\le m}|\ip{y-p_i}{a}|.
\]
The last inequality follows by writing $p_i-p_0=(y-p_0)-(y-p_i)$.
This proves~\eqref{eq:frame}.

Let $B_i$ be the class of $y-p_i$ at $p_i$. By~\eqref{eq:mean}
and the common length of its members,
\begin{align*}
 \frac1{|B_i|}\sum_{v\in B_i}\norm{p_i+v}^2
 &=\norm{p_i}^2+\frac{2}{|B_i|}
    \left\langle p_i,\sum_{v\in B_i}v\right\rangle+\norm{y-p_i}^2\\
 &=\tfrac12 R^2+2\norm{p_i-y/2}^2
 \le \left(\tfrac12+\tfrac{2}{36}\right)R^2=\tfrac59 R^2.
\end{align*}
At least one point $q_i=p_i+v$ in the class has squared norm no
larger than this mean. Since $\sqrt5/3<4/5$, the required points
lie in $B_{\theta R}$.
\end{proof}

\subsection{Normalization and polynomial growth}\label{ss:normal}

The horizontal coordinates $z_n(p)$ tend to $p$ at an unknown
rate. We start with an exact expression for the contribution of
the last coordinate to a squared distance. For $p,p+v\in P$, put
\[
 L_n(p,v)=
 \left(
 \frac{\norm{z_n(p+v)}^2-\norm{z_n(p)}^2}
 {\sqrt{1-h_n^2\norm{z_n(p+v)}^2}
   +\sqrt{1-h_n^2\norm{z_n(p)}^2}}
 \right)^2.
\]
Rationalizing the difference of the two square roots in $\Phi_n$
and dividing the squared distance by $h_n^2$ gives
\begin{equation}\label{eq:vertical}
 d_n(p,p+v)^2=\norm{\Delta_v z_n(p)}^2+h_n^2 L_n(p,v).
\end{equation}
For each fixed $p,v$, the denominator inside the square tends
to $2$. We obtain
\begin{equation}\label{eq:L}
 L_n(p,v)\ \longrightarrow\
 L(p,v):=\frac14\big(\norm{p+v}^2-\norm{p}^2\big)^2
        =\left(\ip{p}{v}+\tfrac12\norm{v}^2\right)^2 .
\end{equation}
We shall compare~\eqref{eq:vertical} for displacements in the same
class. We first separate the horizontal quadratic forms that
are constant on each class from those that affect the comparison.

\begin{lemma}\label{l:def}
Let $P$ and $\mathcal C(p)$ be as in Section~\ref{ss:limit},
with $h_n\to0$ and~\eqref{eq:packcover}--\eqref{eq:local} in force.
There exist $\lambda\in[0,1]$ and a map $u:P\to\R^m$ of polynomial
growth such that for every $p\in P$ and $B\in\mathcal C(p)$ of length $r$,
\begin{align}
 \frac1{|B|}\sum_{v\in B}\Delta_v u(p)
     &=-\frac{\lambda}{2}r^2p, \label{eq:first}\\
 2\ip{v}{\Delta_v u(p)}+\lambda L(p,v)
     &\quad\text{is independent of }v\in B. \label{eq:second}
\end{align}
If $\lambda=0$, then $u$ is not the restriction of an affine map.
\end{lemma}

\begin{proof}
We first separate the linear part of $z_n$ from the error to
be normalized. By~\eqref{eq:Delone}, $P$ spans $\R^m$, since
points of $\R^m$ can be arbitrarily far from any proper linear
subspace. Choose
a basis $\xi_1,\ldots,\xi_m$ of $\R^m$ in $P$. Since $z_n(0)=0$,
we can interpolate $z_n$ at the origin and these basis points
by the linear map
\[
 A_n=[z_n(\xi_1)\ \cdots\ z_n(\xi_m)]
         [\xi_1\ \cdots\ \xi_m]^{-1}.
\]
Thus $A_n\to I$. Define $w_n(p)=z_n(p)-A_np$ whenever $z_n(p)$
is defined. Then $w_n$ vanishes on the chosen basis and at $0$,
and $w_n(p)\to0$ for every fixed $p\in P$.

The squared norm of $A_nv$ is $v^\top A_n^\top A_n v$.
Let $\Sym_m$ be the space of real symmetric $m\times m$ matrices
with inner product $\ip{H}{J}_{\mathrm F}=\tr(H^\top J)$
and associated Frobenius norm $\norm{\cdot}_{\mathrm F}$. Set
\[
 \mathcal W=\{H\in\Sym_m:
 v^\top H v=w^\top H w\ \text{whenever }v\sim_p w
 \text{ for some }p\in P\}.
\]
Each equality is linear in $H$, so this is a closed subspace.
It contains $I$ by equality of the limiting lengths. Decompose
\[
 A_n^\top A_n=M_n+J_n,\qquad
 M_n\in\mathcal W,\quad J_n\in\mathcal W^\perp .
\]
The contribution of $M_n$ cancels exactly when comparing members
of any one class. The remaining matrix $J_n$ tends to zero, since
it is the orthogonal projection of $A_n^\top A_n-I$ onto
$\mathcal W^\perp$.

Enlarge $R_0$ in Lemma~\ref{l:inner} to contain all the basis
points in $B_{R_0}$. For all sufficiently large $n$ define
\begin{equation}\label{eq:eps}
 \varepsilon_n=\max\left\{h_n^2,\ \norm{J_n}_{\mathrm F},\
                    \max_{p\in P\cap B_{R_0}}\norm{w_n(p)}\right\}.
\end{equation}
The innermost maximum is over a fixed finite set. Thus
$\varepsilon_n>0$ and $\varepsilon_n\to0$. The three terms control
the contribution of the last coordinate, the part of the linear
change which affects comparisons, and the residual error on the
initial ball, respectively.

Although the definition of $\varepsilon_n$ uses $w_n$ only
on $B_{R_0}$, we claim that for every fixed $y\in P$,
\begin{equation}\label{eq:point}
 \norm{w_n(y)}=O_y(\varepsilon_n).
\end{equation}
The implicit constant may depend on $y$ but is independent of $n$.
We use induction on the balls $B_{R_0\theta^{-j}}$ for
$j=0,1,\ldots$, with $\theta=4/5$. The initial case is
\eqref{eq:eps}. Suppose the assertion holds in the preceding ball
and fix a point $y$ in the new ball outside the preceding one.
The points $p_i,q_i$ supplied by Lemma~\ref{l:inner} satisfy
\[
 \max\{\norm{p_i},\norm{q_i}\}\le\theta\norm{y}
 \le R_0\theta^{-(j-1)}.
\]
Write $v_i=y-p_i$ and $t_i=q_i-p_i$. Since $v_i\sim_{p_i}t_i$,
we have $d_n(p_i,y)^2=d_n(p_i,q_i)^2$ for large $n$. We may use
these $m+1$ equalities simultaneously, since $y$ and all the
comparison points are fixed.

By~\eqref{eq:vertical} the horizontal increment towards $y$ enters
through the square of
$A_n v_i-w_n(p_i)+w_n(y)$. Expanding just the terms containing
$w_n(y)$ and moving the others to the right gives
\begin{equation}\label{eq:subtract}
 \begin{split}
 2\ip{A_n y-z_n(p_i)}{w_n(y)}+\norm{w_n(y)}^2
 &=\norm{A_n t_i+w_n(q_i)-w_n(p_i)}^2\\
 &\quad-\norm{A_n v_i-w_n(p_i)}^2\\
 &\quad+h_n^2\big(L_n(p_i,t_i)-L_n(p_i,v_i)\big).
 \end{split}
\end{equation}
Here $A_n v_i-w_n(p_i)=A_n y-z_n(p_i)$. By induction both
$w_n(q_i)$ and $w_n(p_i)$ are $O_y(\varepsilon_n)$. Since $A_n$
is bounded, the identity
$\norm{a+b}^2-\norm{a}^2=2\ip{a}{b}+\norm{b}^2$ shows that
the first two squares on the right differ from $\norm{A_n t_i}^2$
and $\norm{A_n v_i}^2$, respectively, by $O_y(\varepsilon_n)$.
Their principal terms satisfy
\begin{align*}
 \big|\norm{A_n t_i}^2-\norm{A_n v_i}^2\big|
 &=|t_i^\top J_n t_i-v_i^\top J_n v_i|\\
 &\le \norm{J_n}_{\mathrm F}(\norm{t_i}^2+\norm{v_i}^2)
 =O_y(\varepsilon_n).
\end{align*}
The equality uses $M_n\in\mathcal W$, and the inequality uses
$\norm{J_n}_{\mathrm{op}}\le\norm{J_n}_{\mathrm F}$.
The only term on the right of~\eqref{eq:subtract} which still
depends on $z_n(y)$ is $-h_n^2L_n(p_i,v_i)$. For fixed $y$,
we already know that $z_n(y)\to y$ and $z_n(p_i)\to p_i$.
Hence~\eqref{eq:L} gives $L_n(p_i,v_i)=O_y(1)$ without any
estimate on the rate of convergence of $z_n(y)$. The same
bound holds for $L_n(p_i,t_i)$. Since $h_n^2\le\varepsilon_n$,
the entire right side is $O_y(\varepsilon_n)$.

Subtract the equation for $i=0$ from each equation for
$1\le i\le m$. Both the square $\norm{w_n(y)}^2$ and the term
$2\ip{A_ny}{w_n(y)}$ cancel. We obtain
\[
 2\ip{z_n(p_0)-z_n(p_i)}{w_n(y)}=O_y(\varepsilon_n),
 \qquad 1\le i\le m.
\]
The coefficient matrix tends to the matrix with rows
$2(p_0-p_i)^\top$, which is invertible by affine independence.
By continuity of inversion, the inverse matrices are bounded for
large $n$ with $y$ fixed. Multiplication by these inverses proves
\eqref{eq:point} and completes the induction. This argument has
not assumed any rate of convergence of $z_n(y)$ to $y$.

By~\eqref{eq:eps} the ratios $h_n^2/\varepsilon_n$ and
$J_n/\varepsilon_n$ are bounded. By~\eqref{eq:point} the same
holds for $w_n(p)/\varepsilon_n$ at each fixed point $p$. Taking
a subsequence for the first two ratios and then a diagonal
subsequence over the countable set $P$, we may assume that
\[
 \frac{h_n^2}{\varepsilon_n}\longrightarrow\lambda,\qquad
 \frac{J_n}{\varepsilon_n}\longrightarrow J,\qquad
 \frac{w_n(p)}{\varepsilon_n}\longrightarrow w(p)
 \quad(p\in P).
\]
Here $0\le\lambda\le1$ and $J\in\mathcal W^\perp$. Dividing
\eqref{eq:eps} by $\varepsilon_n$ and using continuity of the
maximum of finitely many numbers yields
\begin{equation}\label{eq:nonzero}
 \max\left\{\lambda,\ \norm{J}_{\mathrm F},\
              \max_{p\in P\cap B_{R_0}}\norm{w(p)}\right\}=1 .
\end{equation}

Fix $B\in\mathcal C(p)$ of length $r$. Substituting
$z_n(p)=A_np+w_n(p)$ in~\eqref{eq:raw}, we see that the linear
part contributes $A_n\sum_{v\in B}v/|B|=0$ by~\eqref{eq:mean}.
Since $\norm{e_n(p,B)}/\varepsilon_n\le
\norm{e_n(p,B)}/h_n^2\to0$, division by $\varepsilon_n$
and passage to the limit, using $d_n(p,p+v)\to r$ for $v\in B$,
give
\begin{equation}\label{eq:wmean}
 \frac1{|B|}\sum_{v\in B}\Delta_v w(p)
       =-\frac{\lambda}{2}r^2p .
\end{equation}

For each $v\in B$, expansion of~\eqref{eq:vertical} gives
\begin{align*}
 \frac{d_n(p,p+v)^2-v^\top M_n v}{\varepsilon_n}
 &=v^\top\frac{J_n}{\varepsilon_n}v
   +2\left\langle A_nv,\frac{\Delta_v w_n(p)}{\varepsilon_n}\right\rangle\\
 &\quad+\frac{\norm{\Delta_v w_n(p)}^2}{\varepsilon_n}
        +\frac{h_n^2}{\varepsilon_n}L_n(p,v).
\end{align*}
The left side is constant for $v\in B$ once $n$ is sufficiently
large. Indeed, both terms of the numerator are constant there.
By~\eqref{eq:point}, $\norm{\Delta_v w_n(p)}=O_{p,v}(\varepsilon_n)$,
so the third term on the right tends to zero. Using $A_n\to I$
and~\eqref{eq:L}, we conclude that
\begin{equation}\label{eq:F}
 v^\top Jv+2\ip{v}{\Delta_v w(p)}+\lambda L(p,v)
 \quad\text{is constant for }v\in B.
\end{equation}
Set $u(p)=w(p)+Jp/2$. Then
$\Delta_v u(p)=\Delta_v w(p)+Jv/2$. The added term averages to zero
by~\eqref{eq:mean}, and twice its inner product with $v$ is
$v^\top Jv$. Thus~\eqref{eq:wmean} and~\eqref{eq:F} give
\eqref{eq:first} and~\eqref{eq:second}, respectively.

Suppose now that $\lambda=0$ and $u$ agrees on $P$ with an affine
map. Then so does $w$. Since $w$ vanishes at the origin and on the
chosen basis, that affine map for $w$ must be zero. Equation~\eqref{eq:F}
then says that $v^\top Jv$ is constant on every class at every point.
Thus $J\in\mathcal W\cap\mathcal W^\perp=\{0\}$. This contradicts
\eqref{eq:nonzero}, proving the assertion about affine maps.

It remains to prove that $u$ has polynomial growth.
The implicit constant in~\eqref{eq:point} depends on $y$, so
we use~\eqref{eq:second} to estimate $u$ on successive balls.
For $R\ge0$ put
\[
 M(R)=\max\{\norm{u(p)}:p\in P\cap B_R\}.
\]
This is finite and nondecreasing. For $y\in P$ with $R=\norm{y}>R_0$,
use the points of Lemma~\ref{l:inner}. Apply~\eqref{eq:second} at
$p_i$ to $y-p_i$ and $q_i-p_i$, and collect the terms containing
$u(y)$. We obtain
\begin{align*}
 2\ip{y-p_i}{u(y)}
 &=2\ip{q_i-p_i}{u(q_i)}+2\ip{y-q_i}{u(p_i)}\\
 &\quad+\lambda\big(L(p_i,q_i-p_i)-L(p_i,y-p_i)\big).
\end{align*}
Both $\norm{q_i-p_i}$ and $\norm{y-q_i}$ are at most $2R$, and
$\norm{u(p_i)},\norm{u(q_i)}\le M(\theta R)$. For $b=y,q_i$,
\[
 0\le L(p_i,b-p_i)
   =\tfrac14\big(\norm{b}^2-\norm{p_i}^2\big)^2\le R^4/4.
\]
The absolute difference of the two $L$-terms is at most $R^4/4$.
Dividing by $2$ and applying~\eqref{eq:frame} with $a=u(y)$ gives
\[
 \norm{u(y)}\le 4K M(\theta R)+KR^3/8 .
\]
For arbitrary $R\ge R_0$, apply this estimate with $\norm{y}$
in place of $R$ for $R_0<\norm{y}\le R$, and use $M(R_0)$ for the
other points. Monotonicity gives
\[
 M(R)\le M(R_0)+4K M(\theta R)+KR^3/8.
\]
Let $H(R)=1+M(R)+R^3$. Then $H(R)\le A H(\theta R)$ for
$R\ge R_0$, where one may take
$A=\max\{1+M(R_0),4K,(1+K/8)\theta^{-3},2\}$.
For $R>R_0$ set
$j=\lceil\log(R/R_0)/\log(1/\theta)\rceil$. Since
$\theta^j R\le R_0$ and $\theta^{j-1}R>R_0$, iteration yields
\[
 H(R)\le A^j H(\theta^jR)
 \le A H(R_0)(R/R_0)^{\log A/\log(1/\theta)} .
\]
Together with the bound on the initial ball, this proves polynomial
growth.
\end{proof}

\subsection{Polynomial extension by averaging}\label{ss:average}

We extend $u$ to a polynomial on $\R^m$ by averaging over shells.
Both the extension and the second moment estimate in
Section~\ref{ss:moments} use the following count. Let
$N(x,R)=|P\cap B_R(x)|$. For every $x\in\R^m$ and $R>C$,
\begin{equation}\label{eq:count}
 \left(\frac{R-C}{C}\right)^m\le N(x,R)\le (2R+1)^m .
\end{equation}
Indeed, the open balls of radius $1/2$ about the points counted by
$N(x,R)$ are disjoint and contained in $B_{R+1/2}(x)$.
Comparing volumes gives the upper bound, valid for every $R\ge0$.
For the lower bound, every point of $B_{R-C}(x)$ is within $C$
of some point of $P$, which necessarily belongs to $B_R(x)$.
Thus $N(x,R)$ balls of radius $C$ cover $B_{R-C}(x)$.

Choose a radial function $\eta\in C_c^\infty(\R^m)$ with $0\le\eta\le1$
such that $\eta=1$ on $B_1$ and $\eta=0$ outside $B_2$. Here radial
means that $\eta(z)$ depends only on $\norm{z}$.
For $T\ge\max\{1,2C\}$ set
\[
 b_T(x)=\sum_{y\in P}\eta((y-x)/T).
\]
The sum is locally finite. By~\eqref{eq:count},
\begin{equation}\label{eq:denom}
 c_1T^m\le N(x,T)\le b_T(x)
 \le N(x,2T)\le c_2T^m
\end{equation}
for positive constants $c_1,c_2$ independent of $x$ and $T$.

\begin{lemma}\label{l:pol}
Let $P$ satisfy~\eqref{eq:Delone}, let $u:P\to\R^m$ have
polynomial growth and fix $\lambda\in[0,1]$. For $p\in P$ and $r>0$,
put $V_r(p)=\{v:p+v\in P,\ \norm{v}=r\}$. Suppose that whenever
$V_r(p)\ne\varnothing$,
\[
 \frac{1}{|V_r(p)|}\sum_{v\in V_r(p)}\Delta_v u(p)
     =-\frac{\lambda}{2}r^2p .
\]
Then $u$ extends uniquely to a polynomial map on $\R^m$.
\end{lemma}

The shell hypothesis holds for the map of Lemma~\ref{l:def} by
averaging~\eqref{eq:first} with weights $|B|$ over the classes of
each length. For a full lattice this lemma also follows from
Hua, Jost and Li-Jost~\cite[\href{https://arxiv.org/abs/1112.6284v3}{Theorem~1.5}]{HJL}. Indeed, choose a
finite union $S$ of nonzero shells about $0$ containing a lattice
basis. For the Cayley graph Laplacian
$\Delta_S u(p)=\sum_{v\in S}(u(p+v)-u(p))$ we have
$\Delta_S u(p)=-(\lambda/2)(\sum_{v\in S}\norm{v}^2)p$.
Since $S=-S$, we have $\sum_{v\in S}v=0$. Thus $\Delta_S$
annihilates linear maps and $\Delta_S^2 u=0$. Word length with respect
to $S$ dominates a positive multiple of Euclidean length.
The cited theorem gives polynomiality in lattice coordinates.
The following argument works on any Delone set satisfying the stated hypotheses.

\begin{proof}
Choose an integer $s\ge3$ and $C_0>0$ such that
$\norm{u(y)}\le C_0(1+\norm{y})^s$ on $P$.
Define
\[
 a_T(x)=\sum_{y\in P}\eta((y-x)/T)
      \left(u(y)+\frac{\lambda}{2}\norm{y-x}^2x\right),
 \qquad f_T(x)=\frac{a_T(x)}{b_T(x)} .
\]
The functions are smooth because their defining sums are locally
finite and~\eqref{eq:denom} bounds the denominator away from zero.

To see that $f_T$ agrees with $u$ on $P$, fix $p\in P$.
In $a_T(p)-b_T(p)u(p)$ the term $y=p$ vanishes.
For each nonempty shell $V_r(p)$, choose $v_0\in V_r(p)$. Since $\eta$ is radial, the
contribution of this shell is
\[
 \eta(v_0/T)\left(\sum_{v\in V_r(p)}\Delta_v u(p)
                     +\frac{\lambda}{2}|V_r(p)|r^2p\right)=0
\]
by hypothesis. Only finitely many shells meet the support
of the weight. Adding these equalities gives
\begin{equation}\label{eq:interp}
 f_T(p)=u(p)\qquad(p\in P).
\end{equation}

We next estimate the derivatives of $f_T$ on a fixed ball
$B_R$. For a multi-index $\beta=(\beta_1,\ldots,\beta_m)$
write $|\beta|=\sum_i\beta_i$ and
$\partial^\beta=\partial_1^{\beta_1}\cdots\partial_m^{\beta_m}$.
We claim that, uniformly for $x\in B_R$ and $|\beta|\le s+1$,
\begin{equation}\label{eq:derivatives}
 \partial^\beta b_T(x)=O(T^{m-|\beta|}),\qquad
 \partial^\beta a_T(x)=O_R(T^{m+s-|\beta|}).
\end{equation}
Every derivative of $\eta((y-x)/T)$ of order $j$ is bounded by
a constant times $T^{-j}$ and is zero unless $\norm{y-x}\le2T$.
There are $O(T^m)$ such points by~\eqref{eq:count}, which proves
the first bound. Each such $y$ satisfies $\norm{y}\le R+2T$,
so $\norm{u(y)}=O_R(T^s)$. This proves the second bound for the
part involving $u(y)$.

The correction $\norm{y-x}^2x$ has total degree three in $(x,y)$.
Its derivatives of order $i\le3$ in $x$ have norm $O_R(T^{3-i})$
on this range, and all derivatives of higher order vanish. By
the product rule, when $i$ derivatives fall on the correction,
the corresponding summand is
\[
 O_R(T^{3-i}T^{-(|\beta|-i)})=O_R(T^{3-|\beta|})
 =O_R(T^{s-|\beta|}).
\]
Summing over $y$ proves~\eqref{eq:derivatives}.

We infer by induction on $|\beta|$ that
\begin{equation}\label{eq:ratio}
 \partial^\beta f_T(x)=O_R(T^{s-|\beta|}),\qquad |\beta|\le s+1.
\end{equation}
For $|\beta|=0$ this follows from~\eqref{eq:denom}
and~\eqref{eq:derivatives}. For the induction step, differentiate
$b_T f_T=a_T$ to obtain
\[
 b_T\partial^\beta f_T=\partial^\beta a_T-
 \sum_{\substack{\gamma\le\beta\\|\gamma|>0}}
 \binom{\beta}{\gamma}(\partial^\gamma b_T)
                       (\partial^{\beta-\gamma}f_T).
\]
Here $\gamma\le\beta$ is understood coordinatewise. By induction
each product is $O_R(T^{m-|\gamma|+s-|\beta-\gamma|})
=O_R(T^{m+s-|\beta|})$. Division by the lower bound for $b_T$
proves~\eqref{eq:ratio}.

Let $Q_T$ be the Taylor polynomial of $f_T$ at the origin
of order $s$. For $x\in B_R$, apply Taylor's theorem on $[0,1]$
to $t\mapsto f_T(tx)$. For $x^\beta=\prod_i x_i^{\beta_i}$ and
$\beta!=\prod_i\beta_i!$, the chain rule gives
\[
 \frac{d^{s+1}}{dt^{s+1}}f_T(tx)=
 \sum_{|\beta|=s+1}\frac{(s+1)!}{\beta!}\,x^\beta
                 (\partial^\beta f_T)(tx).
\]
Each term is $O_R(T^{-1})$ by~\eqref{eq:ratio}. Since $tx\in B_R$
for $0\le t\le1$, the one-variable remainder estimate yields
\[
 \sup_{x\in B_R}\norm{f_T(x)-Q_T(x)}=O_R(T^{-1}).
\]
In view of~\eqref{eq:interp}, $Q_T(p)\to u(p)$ for every $p\in P$.

We justify that these pointwise limits come from a single
polynomial. No nonzero scalar polynomial can vanish on $P$.
Indeed, let $Q$ be such a polynomial of degree $b$, with nonzero
homogeneous part $Q_b$ of degree $b$. For each $x\in\R^m$ choose
$p_T\in P$ with $\norm{p_T-Tx}\le C$. Then $p_T/T\to x$ and
\[
 0=T^{-b}Q(p_T)=Q_b(p_T/T)+o(1)\longrightarrow Q_b(x).
\]
This would give $Q_b=0$ on $\R^m$.

Consequently the evaluation functionals at points of $P$ span
the dual of the finite-dimensional space of scalar polynomials
of degree at most $s$. Otherwise their common kernel would
contain a nonzero polynomial. Select a basis of these functionals
and use the monomials as a basis of the polynomial space. The
corresponding evaluation matrix is invertible and independent of
$T$. For each component of $Q_T$, its values at the selected
points converge. Multiplying by the inverse matrix shows that all
its coefficients converge. The resulting polynomial map agrees
with $u$ on $P$. Applying the same vanishing argument to the
difference of any two extensions proves uniqueness.
\end{proof}

\subsection{A discrete second moment}\label{ss:moments}

By Lemma~\ref{l:pol} the map $u$ has a unique polynomial extension
to $\R^m$, which we also denote by $u$. We use the polynomial
in~\eqref{eq:L} for arbitrary $x,z\in\R^m$ and write
\[
 L(x,z)=\left(\ip{x}{z}+\tfrac12\norm{z}^2\right)^2,\qquad
 F(x,z)=2\ip{z}{u(x+z)-u(x)}+\lambda L(x,z).
\]
By~\eqref{eq:second}, $F(p,v)$ is constant as $v$ ranges over a
fixed class $B\in\mathcal C(p)$. We use this fact to estimate how
a weighted sum of squares changes when its center moves. The two
identities in~\eqref{eq:weights} below account for the derivatives
of the squared factor and of the weight, respectively.

For a smooth scalar function of $x$ and $z$, put
$\mathcal D=\nabla_z-\nabla_x$, with both gradients regarded as
column vectors. This operator arises when the endpoint $y=x+z$
is held fixed. Indeed, for any such function $G$,
\[
 \nabla_x\big[G(x,y-x)\big]
 =(\nabla_xG)(x,y-x)-(\nabla_zG)(x,y-x)
 =-(\mathcal DG)(x,y-x).
\]
Write $Du(x)=(\partial_j (u(x))_i)_{i,j=1}^m$ for the Jacobian
matrix. Put $b=\ip{x}{z}+\norm{z}^2/2$. Since $\nabla_z b=x+z$
and $\nabla_x b=z$, we have
\begin{align*}
 \nabla_z F(x,z)
 &=2\big(u(x+z)-u(x)\big)+2Du(x+z)^\top z+2\lambda b\,(x+z),\\
 \nabla_x F(x,z)
 &=2\big(Du(x+z)-Du(x)\big)^\top z+2\lambda b\,z .
\end{align*}
Subtracting cancels the two terms containing $Du(x+z)$.
Since $2\lambda b\,x=\lambda\norm{z}^2x+2\lambda xx^\top z$,
we obtain
\begin{equation}\label{eq:gradient}
 \mathcal D F(x,z)
 =2\big(u(x+z)-u(x)\big)+\lambda\norm{z}^2x
   +2\big(Du(x)^\top+\lambda xx^\top\big)z .
\end{equation}

Let $p\in P$ and let $B\in\mathcal C(p)$ have common length $r$.
Summing~\eqref{eq:gradient} over $v\in B$ gives
\begin{align*}
 \sum_{v\in B}\mathcal D F(p,v)
 &=2\sum_{v\in B}\Delta_v u(p)+\lambda |B|r^2p
   +2\big(Du(p)^\top+\lambda pp^\top\big)\sum_{v\in B}v
 =0 .
\end{align*}
Indeed, the first two terms cancel by~\eqref{eq:first}, and
the last vanishes by~\eqref{eq:mean}. Denote the common value
of $F(p,v)$ on $B$ by $c_B$. The chain rule and~\eqref{eq:mean}
now give
\begin{align*}
 \sum_{v\in B}\mathcal D(F^2)(p,v)
   &=2c_B\sum_{v\in B}\mathcal D F(p,v)=0,\\
 \sum_{v\in B}v F(p,v)^2&=c_B^2\sum_{v\in B}v=0 .
\end{align*}
These identities hold separately on each class, even if two
classes of the same length have different values of $c_B$.
Both summands also vanish at $v=0$, since $F(p,0)=0$.
Let $\psi$ be a continuous compactly supported radial function
on $\R^m$. For every $p\in P$ and $T>0$ we have
\begin{equation}\label{eq:weights}
 \begin{aligned}
  \sum_{y\in P}\mathcal D(F^2)(p,y-p)\,\psi((y-p)/T)&=0,\\
  \sum_{y\in P}(y-p)F(p,y-p)^2\,\psi((y-p)/T)&=0 .
 \end{aligned}
\end{equation}
Indeed, only finitely many terms occur, and the weight is constant
on each class. Without the factor $F(p,y-p)^2$ the second identity
is just radial weighting of~\eqref{eq:mean}. For a related symmetry
condition on measures, see Jaye, Nazarov and Tolsa~\cite[Section~4]{JNT}.

We next choose the degree at which to rescale $F$.
Write $u=\sum_{j\ge0}u_j$, where $u_j$ is homogeneous of degree
$j$ and only finitely many $u_j$ are nonzero. If $\lambda=0$,
let $k=\deg u$. Then $k\ge2$ by Lemma~\ref{l:def}. If $\lambda>0$,
let $k=\max\{3,\deg u\}$, with $k=3$ when $u=0$. Put
\[
 U=u_k,\qquad
 \alpha=\begin{cases}\lambda,&k=3,\\0,&k\ne3.\end{cases}
\]
In each case
\begin{equation}\label{eq:degree}
 k\ge2,\qquad (U,\alpha)\ne(0,0).
\end{equation}
For $\lambda=0$ this holds by the definition of degree. For
$\lambda>0$ and $k=3$ it holds because $\alpha>0$, even if $U=0$.
For $\lambda>0$ and $k>3$ it holds because then $k=\deg u$.
The term $2\ip{z}{u_j(x+z)-u_j(x)}$ is homogeneous of total
degree $j+1$ in $(x,z)$, whereas $L$ has total degree four.
Hence $F$ has degree at most $k+1$, and its component of
degree $k+1$ is
\begin{equation}\label{eq:leading}
 F_0(x,z)=2\ip{z}{U(x+z)-U(x)}+\alpha L(x,z).
\end{equation}
We allow $F_0$ to vanish identically.

For $T\ge1$ put $F_T(x,z)=T^{-(k+1)}F(Tx,Tz)$. By homogeneity,
\begin{equation}\label{eq:scale}
 F_T(x,z)=
  2\sum_{j=0}^k T^{j-k}\ip{z}{u_j(x+z)-u_j(x)}
      +\lambda T^{3-k}L(x,z).
\end{equation}
The coefficient $\lambda T^{3-k}$ tends to $\alpha$. In the only
case with $k<3$ we have $\lambda=0$. All terms in the sum
with $j<k$ tend to zero. Thus the coefficients of $F_T$ converge
to those of $F_0$. Since the degrees are bounded, differentiation
in $x$ and $z$ up to order two preserves coefficient convergence.
There are only finitely many monomials involved and each is bounded
on a fixed compact set. Consequently $F_T$ and all its derivatives
through order two converge uniformly on compact sets to $F_0$
and its corresponding derivatives.

Using the function $\eta$ of Section~\ref{ss:average}, define the
discrete second moment
\begin{equation}\label{eq:moment}
 M_T(x)=\frac1{T^m}\sum_{y\in P}
   F_T(x,y/T-x)^2\,\eta(y/T-x)\qquad (x\in\R^m).
\end{equation}
Here $P$ is fixed. The passage to the limit in $n$ was completed
before the introduction of $T$. In particular, the identities
in~\eqref{eq:weights} hold for every $p\in P$ and every $T>0$.
For fixed $T$ and $x\in B_R$ only points $y\in P\cap B_{T(R+2)}$
can contribute to~\eqref{eq:moment}, since $\norm{y/T-x}\le2$
on the support of the weight. This is a finite set. Thus $M_T$
is smooth and we can differentiate term by term.

We prove that the gradient vanishes at the rescaled points of $P$,
that is,
\begin{equation}\label{eq:critical}
 \nabla M_T(p/T)=0 \qquad(p\in P).
\end{equation}
Write $\eta(z)=\chi(\norm{z})$ and put
\[
 \psi(z)=
 \begin{cases}
 \chi'(\norm{z})/\norm{z},& z\ne0,\\
 0,& z=0.
 \end{cases}
\]
Since $\eta$ is constant on $B_1$, $\psi$ vanishes near the origin.
Thus $\psi$ is continuous, radial and compactly supported, and
$\nabla\eta(z)=z\psi(z)$ for every $z$. Holding $y$ fixed and
writing $z=y/T-x$, the chain rule gives
\begin{align*}
 \nabla_x\big[F_T(x,y/T-x)^2\eta(y/T-x)\big]
 &=-\mathcal D(F_T^2)(x,z)\,\eta(z)\\
 &\quad-zF_T(x,z)^2\psi(z).
\end{align*}
To evaluate this derivative at $x=p/T$, note that
\begin{align*}
 \mathcal D(F_T^2)(x,z)
   &=T^{-(2k+1)}\big(\mathcal D(F^2)\big)(Tx,Tz),\\
 zF_T(x,z)^2&=T^{-(2k+3)}(Tz)F(Tx,Tz)^2 .
\end{align*}
Indeed, the square contributes $T^{-2k-2}$ in both lines.
Differentiation gives an additional factor $T$ in the first,
while $z=T^{-1}(Tz)$ in the second. At $x=p/T$ we have
$Tx=p$ and $Tz=y-p$. Summing the derivatives therefore yields
\begin{align*}
 -T^m\nabla M_T(p/T)
 &=T^{-(2k+1)}\sum_{y\in P}
      \mathcal D(F^2)(p,y-p)\,\eta((y-p)/T)\\
 &\quad+T^{-(2k+3)}\sum_{y\in P}
      (y-p)F(p,y-p)^2\,\psi((y-p)/T).
\end{align*}
The two sums vanish by~\eqref{eq:weights} with weights $\eta$
and $\psi$, respectively. This proves~\eqref{eq:critical}.

We next bound the Hessian of $M_T$. Fix $R>0$. By~\eqref{eq:scale},
$F_T$ and its derivatives through order two are bounded on
$B_{R+1}\times B_2$ independently of $T\ge1$. The same holds
for $G_T(x,z)=F_T(x,z)^2\eta(z)$ by the product rule.
For a fixed $y$ the $(i,j)$ entry of the Hessian of
$x\mapsto G_T(x,y/T-x)$ is
\[
 \big[(\partial_{x_i}-\partial_{z_i})
      (\partial_{x_j}-\partial_{z_j})G_T\big](x,y/T-x).
\]
It vanishes if $\norm{y/T-x}>2$. Otherwise the preceding bounds
apply for $x\in B_{R+1}$. More explicitly, let $C_R$ bound the
absolute values of all second partial derivatives of $G_T$ on
$B_{R+1}\times B_2$ for $T\ge1$. Expanding the two differences of
operators shows that the absolute value of each entry is at most
$4C_R$. The operator norm is at most the Frobenius norm, so this
Hessian has norm at most $K_R=4mC_R$ independently of $y$ and $T$.
For each $x$, at most $N(Tx,2T)$ summands can contribute.
Using the upper bound in~\eqref{eq:count}, we obtain
\[
 \norm{D^2 M_T(x)}_{\mathrm{op}}
 \le K_R\,\frac{N(Tx,2T)}{T^m}
 \le K_R(4+T^{-1})^m\le 5^mK_R=:A_R
 \qquad (x\in B_{R+1}).
\]

Let $x\in B_R$ and $T\ge\max\{1,C\}$. By~\eqref{eq:Delone}
choose $p\in P$ with $\norm{Tx-p}\le C$. The segment from $p/T$
to $x$ lies in $B_{R+1}$, since $\norm{x-p/T}\le C/T\le1$.
By~\eqref{eq:critical} and the fundamental theorem of calculus,
\[
 \nabla M_T(x)=
 \int_0^1 D^2 M_T\big(p/T+s(x-p/T)\big)(x-p/T)\,ds .
\]
Consequently $\norm{\nabla M_T(x)}\le A_R C/T$ throughout $B_R$.
Integrating once more, this time on the segment from $0$ to $x$,
gives
\begin{equation}\label{eq:oscillation}
 |M_T(x)-M_T(0)|
 =\left|\int_0^1\ip{\nabla M_T(sx)}{x}\,ds\right|
 \le \frac{A_R CR}{T}\qquad(x\in B_R).
\end{equation}

To bound the moment at the origin, put
\[
 B_*=\sup\{|F_T(0,z)|:T\ge1,\ z\in B_2\}.
\]
This is finite by~\eqref{eq:scale}, since $T^{j-k}\le1$ for
$j\le k$, the curvature coefficient is bounded, and each $u_j$
is bounded on $B_2$.
Since $0\le\eta\le1$, another application of~\eqref{eq:count} gives
\[
 0\le M_T(0)\le B_*^2\,\frac{N(0,2T)}{T^m}\le5^m B_*^2=:M_* .
\]
For any fixed $x$, choose $R>\norm{x}$. By~\eqref{eq:oscillation},
\[
 M_T(x)\le M_T(0)+\frac{A_R CR}{T}\le M_*+\frac{A_R CR}{T}
 \qquad(T\ge\max\{1,C\}).
\]
Letting $T\to\infty$ with this choice of $R$ gives
\begin{equation}\label{eq:momentbound}
 \limsup_{T\to\infty}M_T(x)\le M_*
 \qquad\text{for every }x\in\R^m .
\end{equation}
Although $A_R$ may depend on $R$, the bound $M_*$ is the same for
all $x$. The argument does not require $M_T(0)$ to converge.

\begin{proof}[Completion of the proof of Theorem~\ref{t:main}]
\qedmain
We first deduce from~\eqref{eq:momentbound} that $F_0(x,z)$ is
independent of $x$. The point is that a polynomial of bounded
degree which is large somewhere on $B_1$ must remain large on a
ball of fixed radius in $B_1$. The lower bound in~\eqref{eq:count}
will then allow us to control its maximum by the discrete second
moment.

Let $\mathcal P_{k+1}$ be the space of real polynomials in
$z\in\R^m$ of total degree at most $k+1$. For $g\in\mathcal P_{k+1}$
put
\[
 \norm{g}_\infty=\max_{z\in B_1}|g(z)|,\qquad
 \norm{g}_{C^1(B_1)}=\norm{g}_\infty+
                     \max_{z\in B_1}\norm{\nabla g(z)} .
\]
Both maxima exist by compactness. If $\norm{g}_\infty=0$, then for
every $z\in\R^m$ the polynomial $t\mapsto g(tz)$ vanishes for
all $t$ sufficiently close to zero. It is therefore identically
zero, and taking $t=1$ gives $g(z)=0$. This proves positive
definiteness of the first norm and hence of the second. Homogeneity
and the triangle inequality follow from the corresponding properties
of the absolute value and the Euclidean norm.

The monomials of degree at most $k+1$ form a finite basis of
$\mathcal P_{k+1}$. By equivalence of norms on a finite-dimensional
space, there is a constant $D\ge1$, depending only on $m$ and $k$,
such that $\norm{g}_{C^1(B_1)}\le D\norm{g}_\infty$. In particular,
\begin{equation}\label{eq:polygrad}
 \max_{z\in B_1}\norm{\nabla g(z)}\le D\norm{g}_\infty
 \qquad(g\in\mathcal P_{k+1}).
\end{equation}
For completeness, identify a polynomial with its coefficient
vector in the monomial basis. Convergence of the coefficients gives
uniform convergence on $B_1$ of the polynomials and of their first
derivatives, since there are only finitely many monomials. Thus
both norms are continuous in the coefficients. On the Euclidean
unit sphere of coefficient vectors, the first norm has a positive
minimum and the second a finite maximum. Taking the ratio of this
maximum to the minimum and rescaling the coefficient vector gives
the asserted inequality for every nonzero $g$. It also holds for
$g=0$.

Set $r=1/(4D)$. Choose $z_0\in B_1$ with
$|g(z_0)|=\norm{g}_\infty$ and put $w=(1-r)z_0$. For $z\in B_r(w)$,
\[
 \norm{z}\le r+(1-r)\norm{z_0}\le1,\qquad
 \norm{z-z_0}\le r+r\norm{z_0}\le2r .
\]
In particular, $B_r(w)\subset B_1$ even if $z_0$ lies on the
boundary of $B_1$. The segment from $z_0$ to $z$ lies in $B_1$
by convexity. Integrating along this segment and
using~\eqref{eq:polygrad}, we obtain
\begin{align*}
 |g(z)-g(z_0)|
 &=\left|\int_0^1
   \ip{\nabla g(z_0+t(z-z_0))}{z-z_0}\,dt\right|\\
 &\le D\norm{g}_\infty\norm{z-z_0}
 \le 2rD\norm{g}_\infty=\tfrac12\norm{g}_\infty .
\end{align*}
It follows that
\begin{equation}\label{eq:half}
 |g(z)|\ge |g(z_0)|-|g(z)-g(z_0)|
           \ge\tfrac12\norm{g}_\infty
 \qquad(z\in B_r(w)).
\end{equation}

Fix $x\in\R^m$ and $T\ge\max\{1,2C/r\}$. By~\eqref{eq:scale},
$g(z)=F_T(x,z)$ belongs to $\mathcal P_{k+1}$. Indeed, the term
involving $u_j$ has degree at most $j+1$ in $z$, and the term of
degree at most four involving $L$ is absent when $k=2$.
Apply~\eqref{eq:half} to this $g$. The center $w$ may depend on
$x$ and $T$, but the radius $r$ is the same for all $x$ and $T$.
The points $y\in P$ with $y/T-x\in B_r(w)$ are precisely those in
$B_{Tr}(T(x+w))$. Since $Tr\ge2C$, the count satisfies
\[
 N(T(x+w),Tr)\ge
 \left(\frac{Tr-C}{C}\right)^m\ge
 \left(\frac{Tr}{2C}\right)^m
\]
by~\eqref{eq:count}, which holds for every center. For each such
$y$ we have $\eta(y/T-x)=1$ since $B_r(w)\subset B_1$.
All the other summands in~\eqref{eq:moment} are nonnegative.
Restricting the sum to these points gives, by~\eqref{eq:half},
\begin{align*}
 M_T(x)&\ge
 \frac{N(T(x+w),Tr)}{T^m}
       \left(\frac{\norm{F_T(x,\cdot)}_\infty}{2}\right)^2\\
 &\ge\frac14\left(\frac{r}{2C}\right)^m
                         \norm{F_T(x,\cdot)}_\infty^2 .
\end{align*}

For each fixed $x$, the convergence following~\eqref{eq:scale} is
uniform on $\{x\}\times B_1$. Thus
\[
 \left|\norm{F_T(x,\cdot)}_\infty-\norm{F_0(x,\cdot)}_\infty\right|
 \le\max_{z\in B_1}|F_T(x,z)-F_0(x,z)|\longrightarrow0 .
\]
Taking the upper limit in the estimate for $M_T(x)$ and using~\eqref{eq:momentbound}, we get
\begin{equation}\label{eq:uniformF}
 \norm{F_0(x,\cdot)}_\infty^2
 \le4\left(\frac{2C}{r}\right)^m\limsup_{T\to\infty}M_T(x)
 \le4\left(\frac{2C}{r}\right)^m M_* .
\end{equation}
The right side is independent of $x$. Here we have passed to the
limit for one center at a time.

Fix $z\in B_1$ and $x\in\R^m$. By~\eqref{eq:uniformF} applied at
$tx$, the polynomial $t\mapsto F_0(tx,z)$ is bounded on the
whole real line. It must be constant, since the leading term of a nonconstant
polynomial dominates all lower powers as $t\to+\infty$.
Comparison at $t=1$ and $t=0$ gives $F_0(x,z)=F_0(0,z)$.
For arbitrary $z\in\R^m$, the polynomial
$t\mapsto F_0(x,tz)-F_0(0,tz)$ now vanishes for all sufficiently
small $|t|$, since then $tz\in B_1$. It vanishes identically.
Taking $t=1$ proves
\begin{equation}\label{eq:center}
 F_0(x,z)=F_0(0,z)\qquad(x,z\in\R^m).
\end{equation}

We next compare the coefficients of $t^2$ in~\eqref{eq:center}
with $z$ replaced by $tz$. By homogeneity in~\eqref{eq:leading},
\[
 F_0(x,tz)=F_0(0,tz)=t^{k+1}F_0(0,z).
\]
As $k\ge2$, the coefficient of $t^2$ is zero. On the other hand, by~\eqref{eq:leading},
\[
 F_0(x,tz)=2t\ip{z}{U(x+tz)-U(x)}
       +\alpha\left(t\ip{x}{z}+\tfrac12t^2\norm{z}^2\right)^2.
\]
The constant term of $U(x+tz)-U(x)$ is zero, and its coefficient
of $t$ is the derivative at $t=0$, namely $DU(x)z$. In the square,
only the product of the two linear terms contributes to $t^2$.
We conclude that
\begin{equation}\label{eq:quadratic}
 Q_x(z):=2z^\top DU(x)z+\alpha\ip{x}{z}^2=0
 \qquad(x,z\in\R^m).
\end{equation}
As $z^\top DU(x)z$ is a scalar, it equals its transpose
$z^\top DU(x)^\top z$. Thus $Q_x$ is the quadratic form of the
symmetric matrix $DU(x)+DU(x)^\top+\alpha xx^\top$. Taking
$z=e_i$ in~\eqref{eq:quadratic} shows that every diagonal entry
is zero. Taking $z=e_i+e_j$ for $i\ne j$ then shows that twice
the $(i,j)$ entry is zero. Hence
\begin{equation}\label{eq:sym}
 DU(x)+DU(x)^\top=-\alpha xx^\top
 \qquad(x\in\R^m).
\end{equation}

The homogeneity of $U$ now determines $U$ from~\eqref{eq:sym}.
Differentiating $U(tx)=t^kU(x)$ with respect to $t$ at $t=1$
gives Euler's identity
\[
 DU(x)x=kU(x).
\]
Multiplying~\eqref{eq:sym} on the right by $x$ and using this
identity gives
\begin{equation}\label{eq:radial}
 kU(x)+DU(x)^\top x=-\alpha\norm{x}^2x .
\end{equation}
Taking the inner product with $x$, we have
\[
 \ip{x}{DU(x)^\top x}=\ip{DU(x)x}{x}=k\ip{x}{U(x)}.
\]
Thus~\eqref{eq:radial} yields
\[
 2k\ip{x}{U(x)}=-\alpha\norm{x}^4 .
\]
We differentiate this scalar identity with respect to $x$. For
each $j$, the product rule gives
\[
 \partial_j\ip{x}{U(x)}
 =(U(x))_j+\sum_{i=1}^m x_i\,\partial_j(U(x))_i
 =\big(U(x)+DU(x)^\top x\big)_j .
\]
Also $\partial_j\norm{x}^4=2\norm{x}^2\partial_j\norm{x}^2
=4\norm{x}^2x_j$. Dividing the differentiated identity by $2k$
therefore gives
\[
 U(x)+DU(x)^\top x=-\frac{2\alpha}{k}\norm{x}^2x .
\]
Subtracting this equation from~\eqref{eq:radial} eliminates
$DU(x)^\top x$ and gives
\begin{equation}\label{eq:EulerU}
 (k-1)U(x)=-\alpha\left(1-\frac2k\right)\norm{x}^2x .
\end{equation}

If $\alpha=0$, then $U=0$ by~\eqref{eq:EulerU} since $k\ge2$.
This contradicts~\eqref{eq:degree}. In particular, this excludes
the case $k>3$ even when $\lambda>0$.

It remains to consider $\alpha\ne0$. By the definition of $\alpha$
we then have $k=3$, so~\eqref{eq:EulerU} gives
\[
 2U(x)=-\frac{\alpha}{3}\norm{x}^2x,\qquad
 U(x)=-\frac{\alpha}{6}\norm{x}^2x .
\]
For any $z\in\R^m$, we have
$\norm{x+tz}^2=\norm{x}^2+2t\ip{x}{z}+t^2\norm{z}^2$.
Differentiating $U(x+tz)$ at $t=0$ thus gives
\[
 DU(x)z=-\frac{\alpha}{6}
 \left.\frac{d}{dt}\big(\norm{x+tz}^2(x+tz)\big)\right|_{t=0}
 =-\frac{\alpha}{6}\big(2\ip{x}{z}x+\norm{x}^2z\big).
\]
Choose $x\ne0$. Since $m\ge2$, the space $x^\perp$ contains a
nonzero vector $z$. For this choice $\ip{x}{z}=0$, and hence
\[
 Q_x(z)=2\ip{z}{DU(x)z}+\alpha\ip{x}{z}^2
       =-\frac{\alpha}{3}\norm{x}^2\norm{z}^2\ne0,
\]
contrary to~\eqref{eq:quadratic}. This rules out both cases.

We have excluded every sequence with $h_n\to0$ satisfying
\eqref{eq:packcover} and~\eqref{eq:local}. In particular,
if the balanced configurations in the theorem had unbounded
cardinalities, we could take $h_n=\delta(X_n)\to0$ and any
$a_n\in X_n$ as at the beginning of Section~\ref{sec:proof}.
Balance would make every term in~\eqref{eq:local} zero.
Thus their cardinalities are bounded. The fixed-cardinality
argument in Section~\ref{sec:sketch} completes the proof.
\end{proof}

\pagebreak[3]
\subsection{A local consequence}\label{ss:local}

The preceding proof used the mean tangential projection
$\tau_X(x,r)$ only for shells whose radii and distances of their
centers from a chosen point are bounded multiples of the separation
scale. This gives the following quantitative obstruction to balance.

\begin{corollary}\label{c:local}
For every $m\ge2$ and $C>0$ there are constants $K,c,h_0>0$
with the following property. Let $0<h<h_0$ and let $X\subset S^m$
be finite with $|X|\ge2$, $\delta(X)\ge h$ and $\rho(X)\le Ch$.
For every $a\in X$ there are $x\in X$ and $0<r\le Kh$ such that
\[
 \norm{x-a}\le Kh,\qquad X_r(x)\ne\varnothing,\qquad
 \norm{\tau_X(x,r)}\ge ch^3 .
\]
\end{corollary}

\begin{proof}
Suppose that the conclusion fails for fixed $m,C$. For each
positive integer $n$ take $K=n$ and $c=h_0=1/n$ in the negation
of the conclusion. There are then $0<h_n<1/n$, a configuration
$X_n$ satisfying~\eqref{eq:packcover}, and a point $a_n\in X_n$
such that every nonempty shell of radius $0<r\le nh_n$ with
center $x\in X_n\cap B_{nh_n}(a_n)$ satisfies
\[
 \norm{\tau_{X_n}(x,r)}<h_n^3/n .
\]
Fix $R>0$. For $n\ge R$, the maximum in~\eqref{eq:local} is at
most $1/n$, since all its centers and radii are among those just
considered. Hence~\eqref{eq:local} holds for every fixed $R$.
Also $h_n\to0$. This is precisely the sequence excluded in the
proof of Theorem~\ref{t:main}.
\end{proof}

In fact, a positive proportion of the points of $X$ are centers
of such shells. Let $Y$ consist of the $x\in X$ for which there
is a nonempty shell of radius at most $Kh$ with
$\norm{\tau_X(x,r)}\ge ch^3$. By the corollary,
$X\subset\bigcup_{x\in Y}B_{Kh}(x)$. For a fixed $x\in Y$, the
open balls of radius $h/2$ about the points of $X\cap B_{Kh}(x)$
are disjoint in $\R^{m+1}$ and contained in $B_{(K+1/2)h}(x)$.
Comparison of their $(m+1)$-dimensional volumes gives
\[
 |X\cap B_{Kh}(x)|\le
 \left(\frac{(K+1/2)h}{h/2}\right)^{m+1}=(2K+1)^{m+1}.
\]
Summing over $x\in Y$ and using the covering of $X$ gives
\[
 |X|\le\sum_{x\in Y}|X\cap B_{Kh}(x)|
      \le (2K+1)^{m+1}|Y|.
\]
Consequently $|Y|\ge (2K+1)^{-(m+1)}|X|$.
The compactness argument does not give explicit values of
$K,c$ or $h_0$.

\bigskip
\noindent\textbf{Funding.}
This work was supported in part by the National Natural Science
Foundation of China (Grant No.~12371350) and the Fundamental Research
Funds for the Central Universities, Nankai University (No.~63263259).

\bigskip
\noindent\textbf{Declaration of AI use.}
The author used ChatGPT to identify relevant literature, develop and check
the proofs, and write and revise the manuscript. The author takes full
responsibility for the contents of this paper.
The proof of Theorem~\ref{t:main} has also been formally verified in Lean.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}